%% file: c119_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage{flushend}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Local seed counterterms and the noise price of defects in KMS-reversible XXZ dynamics},pdfauthor={Mark Gladden},pdfsubject={C119 / CXS61-12h research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\gap}{gap}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\one}{\mathbf 1}

\title{Local seed counterterms and the noise price of defects\\in KMS-reversible XXZ dynamics}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A conserved low-order loss direction can suppress canonical coherent drift without extra assigned leakage; a defect can remove that direction and create an exactly priced constraint. We study local seed counterterms in exactly Kubo--Martin--Schwinger (KMS) reversible XXZ dynamics, fixing the protected fraction, first-order seeds, bond assignments and correction windows. Homogeneous chains admit an explicit scalar-$Q_2$ fourth-order noise optimum, uniform high-temperature bounds and an imported auxiliary-gap comparison. Their cubic loss is a specified combination of the established Grabowski--Mathieu open-chain charge and the Hamiltonian. For an eight-site chain with background $\eta=1/8$ and a central $\delta ZZ$ defect, retaining scalar $Q_2$ with unrestricted scalar value and imposing ${[H_\delta,Q_3]}=0$, with both correction windows fixed at three sites, has the exact additional leading assigned-noise coefficient $35/256+\delta/288+\delta^2/72$ for every real $\delta\ne0$. Under the same scalar-$Q_2$ constraint the coherent-cancellation price is zero at $\delta=0$, giving a positive two-sided jump. At $\delta=1/16$ the attained increment is $2525/18432$. A polynomial full-class dual, local attaining seeds and an exact projected-commutant classification prove the finite price. For this fixed target, an accepted Lean proof verifies the physical jet constraints, tracial minimum and feasible all-minimizer characterization. Parameter classification and analytic Gibbs estimates have separate proof boundaries.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}
A conserved loss direction can make coherent cancellation free at the minimum assigned-noise cost. A local defect can remove that direction, leaving a positive price even as its strength tends to zero. We exhibit this mechanism and compute its exact price in a fixed local seed family for open XXZ chains.

Exact Kubo--Martin--Schwinger (KMS) reversibility supplies dynamics with a prescribed Gibbs state. Local seeds are dressed by the quarter power of that state, and a canonical coherent completion restores detailed balance. Both the dressed noise and the coherent term can be spatially extended. We ask what leading assigned-noise coefficient local seed corrections must pay to suppress the coherent term at high temperature.
We address this question for open XXZ chains in a fixed family. Half of a first-order paired construction is retained, while the other half admits quadratic corrections on centered three-site windows. The cost is the leading Gibbs-metric noise component outside assigned bonds. We minimize it subject to a scalar second loss coefficient, a sufficient condition for cubic coherent cancellation. Holding the assignments fixed makes the comparison reproducible, but also makes the optimum a property of this representation rather than an intrinsic locality measure of the generator.

The homogeneous calculation yields explicit counterterms, an exact noise coefficient and convergent thermal bounds. At the XX point the leading leakage coefficient increases by a factor approaching $257/120$ relative to the first-order family, while the canonical coherent term changes from a nonzero cubic onset to $O(t^5)$. The cubic loss aligns with a known open-chain conserved charge. A separate eight-spin example tests how much local control remains sufficient after one bond is changed. At the minimum scalar-loss cost, every quadratic minimizer is obstructed against width-three cubic repair, whereas width four suffices. Keeping three-site control instead has an exact attained price. For a central defect this price has a positive limit at zero defect even though the homogeneous coherent price is zero. The proof uses full-class quadratic duality and a finite conserved-loss classification, rather than an inference from generic nonintegrability.

The results concern seed design within an exactly reversible generator. They do not establish strictly finite support for dressed jumps, a universal optimum over generators, a rapid-mixing rate or an implementation advantage. Sections~\ref{sec:construction}--\ref{sec:gap} treat the homogeneous chain; Sections~\ref{sec:defect}--\ref{sec:variants} treat finite defects and their cancellation price, and Section~\ref{sec:evidence} separates the analytic, computational and formal evidence.

\subsection{Established machinery and close precedents}
The KMS construction is established. Fagnola and Umanit\`a characterize thermal duality and the channel structure of symmetric detailed balance~\cite[Theorems 12 and 18]{FagnolaUmanita2010}; Ding, Li and Lin give a finite-jump characterization and the canonical hyperbolic-tangent coherent completion used below~\cite[Theorem 10 and Eqs.~(2.32)--(2.33), v5]{DingLiLin2025}. Quarter-density dressing, channel pairing and the availability of a coherent completion are not contributions of this paper.

The conserved quantity entering our loss expansion is also established. Grabowski and Mathieu give the fourth XYZ charge and its open-boundary correction~\cite[Sec.~5.3]{GrabowskiMathieu1995}\cite[Sec.~5]{GrabowskiMathieu1996}. We identify its precise coefficient in our convention. The contribution is its realization through the specified local seeds and the accompanying constrained noise price, not discovery of another XXZ charge.

Locality and thermalization constraints have an extensive earlier history. \v{Z}nidari\v{c}, Benenti and Casati classify conservation of nearest-neighbor interaction densities by translation-invariant two- and three-site Lindblad generators on periodic rings~\cite[Sec.~II, Theorem VII.4 and Sec.~VII.D]{ZnidaricBenentiCasati2014}. Their global conservation condition is stated in a Schr\"odinger-generator kernel. Here the finite repair map concerns the commutator of a \emph{loss Taylor coefficient} with an open-chain Hamiltonian; the primitive Gibbs dynamics is not required to conserve energy. Our width-four example neither resolves their higher-range question nor establishes a universal noise-range transition.

Tupkary, Dhar, Kulkarni and Purkayastha prove that complete positivity together with their bath-local conservation law forces the dissipator and Lamb shift to act on the bath-coupled subsystem~\cite[Theorem 2]{TupkaryEtAl2023}. They then formulate a thermalization optimization problem and examine small XXZ systems~\cite[Sec.~IV]{TupkaryEtAl2023}. Their subsystem partition and weak-coupling thermalization criterion differ from exact global KMS symmetry and the temperature-expansion objective used here. Detailed balance for a boundary two-site Hamiltonian, as in Ref.~\cite{PalmeroEtAl2019}, likewise differs from detailed balance for the full-chain Gibbs state. We do not claim the first XXZ locality or thermalization optimization.

Exact Gibbs samplers and their approximation frameworks precede this construction~\cite{ChenKastoryanoGilyen2025,ChenEtAl2025Nature,GilyenEtAl2026}. Hahn et al. prove high-temperature local-circuit and mixing results for a specified filtered family and test XXZ targets~\cite{HahnEtAl2026}. Reducing the order of one canonical coherent term alone proves no advantage over those algorithms. Strictly local stabilization is also sensitive to the target and allowed neighborhoods~\cite{GuoEtAl2025,JohnsonTicozziViola2016}; noncommutation by itself is not a general impossibility theorem.

Hahn, Parameswaran and Placke analyze approximate local driving with a coherent term different from the exact sampler, with error guarantees depending on the protocol and its mixing time~\cite{HahnParameswaranPlacke2026}. Their setting makes the distinction between exact coefficient cancellation and finite-tolerance preparation particularly relevant. The exact price below is not a lower bound on approximate preparation resources.

The positive volume-independent auxiliary gap is imported from Bergamaschi and Chen~\cite{BergamaschiChen2026}, with an explicit normalization and metric transfer. The later rapid-mixing extension criteria of Chen and Ding~\cite{ChenDing2026} require a comparison not proved here. These dependencies are separated in Section~\ref{sec:gap}.

\section{Model and resource conventions}\label{sec:model}
Sites are $0,\ldots,N-1$. Let $P^x=X$, $P^y=Y$, $P^z=Z$ denote Pauli matrices, and set
\begin{align}
 h_j&=\tfrac12(X_jX_{j+1}+Y_jY_{j+1})+\eta Z_jZ_{j+1},\label{eq:h}\\
 H_\eta&=\sum_{j=0}^{N-2}h_j,\qquad
 \rho=\frac{e^{-tH_\eta}}{\Tr e^{-tH_\eta}}.\nonumber
\end{align}
The parameter $t$ is dimensionless inverse temperature; physical evolution time, when needed, is $s$. The target $H_\eta$ must not be confused with the auxiliary coherent term $K$ of the engineered generator.

For faithful $\rho$, distinguish the noise inner product and the observable KMS inner product:
\begin{align}
 \langle A,B\rangle_G&=\Tr(\rho A^\dagger B),\label{eq:metrics}\\
 \langle A,B\rangle_{\rm KMS}&=\Tr(\rho^{1/2}A^\dagger\rho^{1/2}B).\nonumber
\end{align}
Thermal reversal $J_\rho(A)=\rho^{1/2}A^\dagger\rho^{-1/2}$ is an antiunitary involution for the first metric. It is not ordinary adjunction. Define
\begin{equation}
 S_t(A)=\rho^{1/4}A\rho^{-1/4}=e^{-t\ad_{H_\eta}/4}A.
\end{equation}
If a seed pair consists of adjoints, $J_\rho$ exchanges its dressed members.

For a list of such paired jumps, the established completion is
\begin{align}
 Q&=\sum_\alpha\ell_\alpha^\dagger\ell_\alpha,\qquad
 K=\frac i2\tanh\left(\frac{t\ad_{H_\eta}}4\right)Q,\label{eq:completion}\\
 \mathcal L(O)&=i[K,O]+\sum_\alpha\ell_\alpha^\dagger O\ell_\alpha
 -\tfrac12\{Q,O\}.\nonumber
\end{align}
Ding--Li--Lin's self-dual form applies after a unitary rotation of each thermal-dual pair~\cite[Theorem 10]{DingLiLin2025}. Indeed, $(\ell_++\ell_-)/\sqrt2$ and $i(\ell_+-\ell_-)/\sqrt2$ are fixed by the antiunitary $J_\rho$; this rotation leaves the generator and $Q$ unchanged. Thus \eqref{eq:completion} is unital, stationary at $\rho$, and self-adjoint in the observable KMS metric. This structural rotation is not used to change the resource assignments below. We use the nonnegative spectral gap of $-\mathcal L$. The sign and the full coherent term in \eqref{eq:completion} are retained.

For general jumps, first subtract their Gibbs means. Let $\Pi_b$ be the $G$-orthogonal projection onto the full complex, Gibbs-centered two-site algebra of bond $b=\{b,b+1\}$. For a fixed assignment $\alpha\mapsto b_\alpha$, define
\begin{align}
 a_\rho&=\sum_\alpha\norm{\ell_\alpha}_G^2,&
 E&=\sum_\alpha\norm{(1-\Pi_{b_\alpha})\ell_\alpha}_G^2,\label{eq:resources}\\
 A_b&=\sum_{\alpha:b_\alpha=b}\norm{\Pi_b\ell_\alpha}_G^2,&
 \sum_b A_b&=a_\rho-E.\nonumber
\end{align}
The coverage requirement is
\begin{equation}\label{eq:coverage}
 A_b\ge \frac{a_\rho}{2N}\quad(0\le b\le N-2).
\end{equation}
Total centered activity is invariant under unitary channel mixing, but the assigned $E$ and $A_b$ need not be. We do not optimize channel rotations, scalar gauges or bond assignments. In particular, a listed-channel count is not a minimum Kraus rank or a hardware-port count.

\section{Protected local seeds}\label{sec:construction}
Set missing bonds $h_{-1}=h_{N-1}=0$. At origin $j$ and axis $a$, write $P=P_j^a$ and
\begin{equation}\label{eq:B}
 B_{j,a}=-\tfrac12\bigl([h_{j-1},P]-[h_j,P]\bigr).
\end{equation}
The operator $B$ is anti-Hermitian. Our $12N$ listed channels are
\begin{align}
 \ell^0_{j,a,\pm}&=2^{-1/2}S_t(P\pm tB_{j,a}/2),\label{eq:family}\\
 \ell^1_{j,a,\pm}&=2^{-1/2}S_t(P\pm tB_{j,a}/2+t^2C_{j,a}+t^3D_{j,a}).\nonumber
\end{align}
The plus sign is assigned to $\max(0,j-1)$, the minus sign to $\min(j,N-2)$. At a chain end both signs have the same bond. Each block carries half the rate of the unweighted paired family. A rotation within the old block can expose the retained onsite-Pauli component for the gap proof, but does not redefine the assignments in \eqref{eq:resources}.

The Hermitian $C,D$ are given in Appendix~\ref{app:seeds}; both fit $[j-1,j+1]\cap[0,N-1]$. Global $\pi$ rotations about each spin axis leave $H_\eta$ invariant. Each seed transforms with the same nontrivial character as $P_j^a$, so every jump in \eqref{eq:family} has zero Gibbs mean exactly. Their dressed supports generally have tails outside the assigned bond and seed window.

\begin{theorem}[Homogeneous construction]\label{thm:uniform}
For $N\ge4$, $|\eta|\le1/8$ and $0<t\le1/10$, the family \eqref{eq:family}, with Appendix~\ref{app:seeds}'s coefficients and completion \eqref{eq:completion}, is primitive and exactly KMS-reversible at \eqref{eq:h}'s Gibbs state. It satisfies
\begin{gather}
 \norm K_\infty\le800Nt^5,\qquad E/a_\rho\le23t^4,\label{eq:mainbounds}\\
 A_b\ge a_\rho/(2N)\quad\hbox{for every bond},\nonumber\\
 6N(1-13/80)^2\le a_\rho\le6N(1+13/80)^2.\nonumber
\end{gather}
With $\kappa_N$ defined in \eqref{eq:kappa}, its gap obeys $\gamma_N\ge\kappa_N/2$. The external theorem of Ref.~\cite{BergamaschiChen2026} supplies a positive $c(t)$ independent of $N$ on this parameter rectangle, and hence
\begin{equation}\label{eq:per-site}
 \gap(-N\mathcal L/a_\rho)>c(t)/17.
\end{equation}
No numerical value of $c(t)$ is asserted. Unit total activity gives the additional factor $1/N$.
\end{theorem}
We prove the cancellation and the convergent resource estimates separately. Polynomial identities in $\eta$ do not extend the resource rectangle.

\subsection{The loss coefficient is an established charge}
Expand $Q(t)=\sum_{k\ge0}t^kQ_k$. Let $H_4^{\rm GM}$ denote exactly the open-chain charge in Appendix~\ref{app:charge}, including both end corrections, with $J_x=J_y=1/2$, $J_z=\eta$.
\begin{lemma}[Loss identities]\label{lem:loss}
For every $N\ge4$ and every real $\eta$,
\begin{align}
 Q_0&=6NI,&Q_1&=8H_\eta,\label{eq:loss}\\
 Q_2&=(3+6\eta^2)(N-1)I,\nonumber\\
 Q_3&=\tfrac13H_4^{\rm GM}+\frac{29+76\eta^2}{24}H_\eta.\label{eq:gm}
\end{align}
Consequently $[H_\eta,Q_k]=0$ for $k\le3$ and
\begin{equation}\label{eq:K5}
 K(t)=t^5\frac i8[H_\eta,Q_4]+O_{N,\eta}(t^6).
\end{equation}
\end{lemma}
The index in $Q_3$ is temperature order; the index in $H_4^{\rm GM}$ is charge labeling. Charge bases can differ by multiples of $H_\eta$, making the convention in \eqref{eq:gm} essential. The 1995 bulk formulas~\cite[Eqs.~(5.13)--(5.14)]{GrabowskiMathieu1995} and the 1996 open-end correction~\cite[Eqs.~(5.3)--(5.4)]{GrabowskiMathieu1996} are direct formula-level precedents.

The recurrence in Appendix~\ref{app:finite} reduces \eqref{eq:loss}--\eqref{eq:gm} to exact Gaussian-rational Pauli arithmetic on $N=4,\ldots,21$ at five distinct rational anisotropies. The explicit clipping map in Lemma~\ref{lem:clipping} gives a representative of length at most $21$; the commutator polynomial degree is at most four. These written reduction arguments, together with all 90 zero-residual cases, supply the computer-assisted proof. The finite tests alone are not an all-size theorem and the reduction has not been formalized in Lean. Four exact tested cases have nonzero $K_5$; no general nonvanishing theorem is inferred from them, and $K$ is not dropped.

\section{Exact constrained noise price}\label{sec:optimum}
For fixed $N$, Hamiltonian, analytic seed family and bond assignments, define
\begin{equation*}
 E_4=\lim_{t\to0}\frac{E(t)}{t^4}.
\end{equation*}
More precisely, before scalar centering write each listed jump as
\begin{equation*}
 \ell_\alpha(t)=\sqrt{\omega_\alpha}\sum_{k\ge0}t^kF_{\alpha,k},
 \qquad \omega_\alpha=\tfrac12.
\end{equation*}
Let $\Pi_b^{(0)}$ be the tracial orthogonal projection onto the full local bond algebra, including identity, and set $\|A\|_0^2=2^{-N}\Tr(A^\dagger A)$. The zero and first jets are assigned-local. The weighted tracial squared off-bond second jets therefore give
\begin{equation*}
 E_4=\sum_\alpha\omega_\alpha
 \bigl\|(1-\Pi_{b_\alpha}^{(0)})F_{\alpha,2}\bigr\|_0^2.
\end{equation*}
Identity is local, so scalar centering does not change this expression. The analytic metric-and-projection argument below shows that $E/a_\rho$ has leading coefficient $E_4/(6N)$, since $a_\rho(0)=6N$. Thus $E_4$ is unnormalized, and each channel's half weight is included exactly once.

We fix the half-rate old block, $B$, the displayed assignments and the centered three-site windows. In the corrected block allow arbitrary complex adjoint-paired quadratic seeds $C+iV$ and $C-iV$, with $C,V$ Hermitian on those windows. The scalar-$Q_2$ constraint refers to the loss of this fixed seed representation before any scalar-gauge change. The leading residual objective uses Gibbs-centered jumps; subtracting a scalar is local and does not alter its leading off-bond component. The exhibited minimizing seeds themselves have zero Gibbs mean.

\begin{theorem}[Scalar-loss constrained optimum]\label{thm:optimum}
For fixed $N\ge4$ and real $\eta$, require the total $Q_2$ of the class above to be scalar. The minimum leading residual cost is
\begin{align}
 E_4^{\min}&=\frac{p_N(\eta)}{768},\label{eq:E4}\\
 p_N(\eta)&=160(N-2)\eta^4+(1896N-4968)\eta^2\nonumber\\
 &\hspace{4em}+257N-661.\nonumber
\end{align}
Appendix~\ref{app:seeds}'s $C$ attains it, and its family satisfies
\begin{equation}\label{eq:coefficient}
 \frac E{a_\rho}=\mathcal C_N(\eta)t^4+O_{N,\eta}(t^5),\qquad
 \mathcal C_N(\eta)=\frac{p_N(\eta)}{4608N}.
\end{equation}
A cubic correction $D$ does not change this coefficient. The optimum is not asserted when scalar $Q_2$ is replaced by $[H_\eta,Q_2]=0$, or when the protected fraction, $B$, windows or assignments vary.
\end{theorem}
\begin{proof}
The degree-zero and degree-one jump terms lie in their assigned bond algebra. After Gibbs centering they therefore have exactly zero complement under $\Pi_b$ at every $t$. At fixed $N,\eta$, the thermal metric and finite-dimensional projections are analytic near zero. The first nonzero residual is $t^2$ times the tracial off-bond projection of the second jump coefficient. Metric and projection changes affect its squared norm only at order five or higher. Also $a_\rho(0)=6N$. Pauli orthogonality gives \eqref{eq:E4}, then \eqref{eq:coefficient}.

For optimality, label each real Pauli coefficient of $C$ by $v=(j,a,w)$. Let $W_v\in\{0,1,2\}$ count the assigned signs whose bonds exclude $w$, and let $B_v$ be the sum of the old second-jump coefficients on those signs. The increment to $E_4$ is
\begin{equation}\label{eq:objective}
 \sum_v\left(B_vc_v+\tfrac12W_vc_v^2\right).
\end{equation}
If $\{P_j^a,w\}=g_vq_v$, then $g_v=0$ or $\pm2$; a nonzero column has only one target word. Nonscalar $Q_2$ cancellation is linear in these columns. The explicit $C$ is feasible, by \eqref{eq:loss}, and satisfies
\begin{equation}\label{eq:KKT}
 B_v+W_vc_v=g_v\lambda_{q_v}.
\end{equation}
Here $\lambda=-J_a^2/6$ for distance-two equal-axis words, $\lambda=7J_bJ_c/8$ for nonedge nearest-neighbor equal-axis words of axis $a$, and zero otherwise, where $b,c$ are the other axes. Appendix~\ref{app:finite} describes the exhaustive local column check.

For any feasible real perturbation $x$, the linear variation equals $\sum_q\lambda_q\sum_{v:q_v=q}g_vx_v=0$. Thus
\begin{equation}\label{eq:distance}
 E_4(C+x)-E_4(C)=\tfrac12\sum_vW_vx_v^2\ge0.
\end{equation}
The baseline second-order coefficients are real in the Hermitian Pauli basis. Opposite imaginary paired corrections cancel in $Q_2$ and add only $\frac12\sum_vW_vv_v^2$ to the cost. They cannot improve the optimum. The zero weights are retained; uniqueness is neither needed nor true.
\end{proof}
The uniform inequality $E/a_\rho\le23t^4$ in Theorem~\ref{thm:uniform} is separate from the fixed-volume remainder in \eqref{eq:coefficient}. For interacting XXZ that remainder is not generally even in $t$. A direct $N=4$, $\eta=1/8$ diagnostic gives a difference of approximately $0.000713677$ between $E/(a_\rho t^4)$ at $t=0.1$ and $t=-0.1$. Negative $t$ is used only as a symmetry diagnostic; the resource theorem has positive $t$.

\subsection{A same-target XX comparison}
At $\eta=0$, the unchanged unweighted $6N$ first-order family has leading coefficient $5(N-2)/(192N)$, while the protected family has $(257N-661)/(4608N)$. The latter also has the stronger fixed-$N$ remainder $O_N(t^6)$ because of the XX sign symmetry. The ratio is
\begin{equation}
 \frac{257N-661}{120(N-2)}\longrightarrow\frac{257}{120}.
\end{equation}
Figure~\ref{fig:cost} shows the exact coefficients and their ratio. Both coefficients are normalized by total centered activity, so the ratio is not merely the ratio of the listed channel counts. The old canonical correction has a nonzero cubic term, while the protected construction has $K=O_N(t^5)$; no nonzero fifth-order coefficient is asserted uniformly in $N$. The two constructions do not dominate one another in all resources.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{noise_price.pdf}
\caption{Exact same-target XX comparison. (a) Leading coefficients $\mathcal C_N=\lim_{t\to0^+}E/(a_\rho t^4)$ for the first-order and protected scalar-loss families. Markers denote integer chain lengths; connecting segments guide the eye. (b) Their ratio approaches $257/120$. Dashed lines show the large-$N$ limits. The two families use the same target and assigned metric; these are leading coefficients, not finite-temperature errors or all-generator optima.}\label{fig:cost}
\end{figure}
The broader, earlier XX exponent theorem has a different optimization domain~\cite[Theorem B; proof in Secs.~3--6]{GladdenDRE5}. We place its statement and versioned proof pointer in Appendix~\ref{app:lineage}, rather than use it as a premise for the present constrained optimum.

\section{Uniform resource bounds}\label{sec:bounds}
Here $N\ge4$, $|\eta|\le1/8$, $0<t\le1/10$ throughout. Put $J=9/8$, so $\norm{h_j}_\infty\le J$, and $q=Jt/2$. Appendix~\ref{app:seeds} gives $\norm C\le1$, $\norm D\le1/4$. An interval-supported $O$ of width $w$ obeys
\begin{equation}\label{eq:commgrowth}
 \norm{\ad_H^m(O)}\le(2J)^m(w+1)_m\norm O.
\end{equation}
At each step a nonzero nested commutator uses an overlapping bond, extending the containing interval by at most one. Counting these choices gives the rising factorial. This local estimate does not introduce an extensive Gibbs condition number; general complex-time locality has much stronger antecedents~\cite{PerezGarciaPerezHernandez2023}.

For unweighted old and corrected jumps, respectively, positive-coefficient norm majorants are
\begin{equation}\label{eq:UV}
 U(t)=\frac{1+q}{(1-q)^3},\qquad
 V(t)=U(t)+\frac{t^2+t^3/4}{(1-q)^4}.
\end{equation}
Expansion of \eqref{eq:B} shows that the unwanted first-order wing cancels: the plus sign leaves $-[h_{j-1},P]/2$ and the minus sign leaves $-[h_j,P]/2$. Each is local to its assigned bond and has norm at most $J$. The positive-series endpoint bounds give
\begin{align}
 \norm{\ell^0-\ell^0_{\le1}}&\le\tfrac{13}{4\sqrt2}t^2,\label{eq:remainders}\\
 \norm{\ell^1-\ell^1_{\le1}}&\le\tfrac{55}{12\sqrt2}t^2.\nonumber
\end{align}
Before the half-rate factor, both jumps lie within $d=Jt+5t^2\le13/80$ of their onsite Pauli. Its thermal norm is one. Contractivity of the actual projection and the inclusion of that centered Pauli give
\begin{equation}\label{eq:activity}
 6N(1-d)^2\le a_\rho\le6N(1+d)^2.
\end{equation}
Each bond receives at least six unweighted activity equivalents from the neighboring origins and the two half-rate blocks. Hence $A_b\ge6(1-d)^2$. Since
\begin{equation}
 2(1-d)^2-(1+d)^2\ge329/6400>0,
\end{equation}
\eqref{eq:coverage} follows. Endpoint extra channels can only improve this bound. The local approximants in \eqref{eq:remainders} yield
\begin{equation}\label{eq:23}
 \frac{E}{a_\rho t^4}\le
 \frac{(13/4)^2+(55/12)^2}{2(1-13/80)^2}
 =\frac{909200}{40401}<23.
\end{equation}

For the coherent term write $F(t)=(U^2+V^2)/2=\sum b_kt^k$. A site's loss coefficient has norm at most $6b_k$ and support within radius $k$ of its origin. Its commutator norm is at most $24J(k+1)b_k$. The \emph{summed} coefficients through degree three commute with $H$; one must subtract those sums before bounding the remaining local pieces.

For Hermitian $H,X$, the known filter inequality is
\begin{equation}\label{eq:filter}
 \norm{\frac i2\tanh(t\ad_H/4)X}\le\frac t8\norm{[H,X]}.
\end{equation}
Indeed, $\tanh x/x=\int_0^1\operatorname{sech}^2(ux)\,du$ is positive definite, normalized to one at zero. Its functional calculus is a mixture of unitary conjugations and is contractive in operator norm. Thus
\begin{equation}\label{eq:Kbound}
 \norm K\le3JNt\sum_{k\ge4}(k+1)b_kt^k.
\end{equation}
All coefficients are nonnegative. Dividing by $Nt^5$ and evaluating at the endpoint $t=1/10$ bounds the entire interval, giving exactly
\begin{equation}
 \frac{16457321422866830511612285}{20895967619684767411712}
 =787.583600\ldots<800.
\end{equation}
This controls the full convergent series, not a finite Taylor fit.

\section{Protected primitivity and imported gap}\label{sec:gap}
The sum of the unmodified signs in \eqref{eq:family} exposes $S_t(P_j^a)$. These operators generate an invertible similarity image of the full spin matrix algebra, so their joint commutant is scalar. Adding the other channels cannot enlarge it. The faithful stationary state and the finite-dimensional irreducibility criterion give primitivity.

For the quantitative statement define
\begin{equation}\label{eq:kappa}
 \kappa_N=\inf_{\substack{Y\ne0\\\Tr(\rho Y)=0}}
 \frac{\sum_{j,a}\norm{[P_j^a,Y]}_{\rm KMS}^2}
 {\norm Y_{\rm KMS}^2}.
\end{equation}
Direct multiplication gives
\begin{equation}\label{eq:isometry}
 \norm{S_t(Y)}_G=\norm Y_{\rm KMS},\qquad
 \Tr(\rho S_t(Y))=\Tr(\rho Y).
\end{equation}
The stationary commutator-square identity implies
\begin{align}
 -\operatorname{Re}\langle S_tY,\mathcal L(S_tY)\rangle_G
 &=\tfrac12\sum_\alpha\norm{[A_\alpha,Y]}_{\rm KMS}^2\nonumber\\
 &\ge\tfrac12\sum_{j,a}\norm{[P_j^a,Y]}_{\rm KMS}^2,\label{eq:transfer}
\end{align}
where $A_\alpha$ are the actual weighted seeds. The retained half block contains the displayed onsite contribution; all other squares are nonnegative. Applying \eqref{eq:transfer} to a nonconstant eigenoperator of the KMS-self-adjoint generator and using \eqref{eq:isometry} gives $\gamma_N\ge\kappa_N/2$. This is a changed-variable eigenvalue comparison.

\paragraph{External premise and normalization.}
Bergamaschi--Chen v2, Definition III.3, Lemma III.4 and Theorem V.1~\cite{BergamaschiChen2026}, identify this onsite-Pauli auxiliary form and give a positive all-volume gap for bounded nearest-neighbor chains. Their Definition II.1 normalizes each bond to norm at most one. Here $\norm{h_\eta}=1+|\eta|$, so take $\widetilde H=(8/9)H_\eta$ and $\widetilde\beta=9t/8$. The Gibbs state is unchanged, the qubit local-dimension parameter is one, and the Pauli form has no extra scale factor. Their bound at $(\widetilde\beta,1)$ supplies $\kappa_N\ge c(t)>0$ uniformly on the stated anisotropy rectangle. The auxiliary generator need not itself be completely positive. Its theorem is an external proof dependency, not a bath implementation.

Combining with \eqref{eq:activity} proves
\begin{equation}
 \frac N{a_\rho}\gamma_N\ge
 \frac{c(t)}{12(1+13/80)^2}>\frac{c(t)}{17}.
\end{equation}
The gap at unit total activity is smaller by $N$. No low-temperature-uniform or numerical lower constant follows from this statement.

\paragraph{Why stronger mixing is still open here.}
Chen--Ding v2~\cite[Fact 1, Theorems 2 and 4, Remark 3]{ChenDing2026} extend their mixing analysis under a \emph{same-variable} KMS Dirichlet-form comparison, with additional positivity conditions for state deviations. The map $S_t$ in \eqref{eq:isometry} need not preserve Hermiticity or those positivity conditions. Equation~\eqref{eq:transfer} alone therefore does not import their rapid-mixing result. A comparison containing $e^{-\beta W}$, with global energy width $W$, as in Ref.~\cite{LedittoChenHsieh2026}, also does not replace the all-volume premise when $W$ grows with $N$. Neither observation rules out a future stronger comparison for this family.

\section{One bond defect and width four repair}\label{sec:defect}
This section is a separate finite target. Let
\begin{equation}\label{eq:defect}
 N=8,\qquad H_{\rm def}=H_{1/8}+\tfrac1{16}Z_3Z_4.
\end{equation}
The altered bond joins zero-based sites $3$ and $4$. Recompute $B$ from this Hamiltonian, then optimize $C$ over the same full-column scalar-$Q_2$ class. Keeping homogeneous coefficients without this retuning is not the problem being solved.

\begin{theorem}[Finite repair-width obstruction]\label{thm:defect}
For \eqref{eq:defect}, the constrained minimum is
\begin{equation}\label{eq:defectcost}
 E_4^{\min}=\frac{407485}{196608},\qquad
 (E/a_\rho)_4=\frac{407485}{9437184}.
\end{equation}
For every quadratic minimizer, no cubic correction whose induced loss has interval width at most three can give $[H_{\rm def},Q_3]=0$. In particular, cubic seeds on origin-containing intervals of width at most three fail. At the specified representative $C_*$, explicit origin-containing width-four cubic seeds give $Q_3=0$, preserving $Q_2$ and \eqref{eq:defectcost}. At that minimum quadratic cost, the minimum cubic seed interval width is therefore four. Section~\ref{sec:price} shows how paying additional quadratic cost restores three-site repair.
\end{theorem}
Here an operator of width at most three means a linear combination of Pauli words each having containing-interval width at most three, not that the whole sum occupies one common interval. Actual dressed jump support is a different resource.

\subsection{The exact separating functional}
Appendix~\ref{app:witness} lists a 19-term real functional $\Lambda$ on the imaginary Pauli coefficients of anti-Hermitian operators. For one literal minimizing representative $C_*$, Gaussian-rational arithmetic establishes
\begin{align}
 \Lambda([H_{\rm def},R])&=0
 &&(\operatorname{width}(R)\le3),\label{eq:ann}\\
 \Lambda([H_{\rm def},Q_3^{C_*}])&=-35/256.\label{eq:nonzero}
\end{align}
There are 304 distinct words in the first check, including identity. They form a basis of the allowed loss space, so linearity extends \eqref{eq:ann} to all its Hermitian elements. A symmetry-reduced $96\times39$ matrix has rank $38$ and augmented rank $39$, but that observation is only diagnostic; the full-space witness is the certificate.

The retuned $C_*$ is specified by the exact diagonal optimization algorithm in Appendix~\ref{app:defectdata}, and all its coefficients are supplied in the accompanying machine-readable data. The 1248 real columns satisfy scalar-$Q_2$ feasibility and the stationarity equations. Formula~\eqref{eq:distance}, together with the nonnegative imaginary squares, then proves the minimum in \eqref{eq:defectcost}.

\subsection{Why every minimizer is obstructed}
Write a feasible difference from $C_*$ as the adjoint-paired quadratic additions $U+iV$ and $U-iV$, with $U,V$ Hermitian. Let $u_v,v_v$ be their real Pauli coefficients and put $T=-\ad_{H_{\rm def}}/4$. The real KKT identity and opposite-sign imaginary squares give
\begin{equation}\label{eq:complexdistance}
 \Delta E_4=\tfrac12\sum_v W_v(u_v^2+v_v^2).
\end{equation}
Equality therefore forces every positive-weight coordinate to vanish. The remaining words lie in the intersection of the two assigned bonds: the onsite algebra at an interior origin, or the common bond at an endpoint.

With the half-rate convention of \eqref{eq:family}, direct expansion through degree three gives
\begin{equation}\label{eq:complexvariation}
 \delta Q_3=\sum_{j,a}\left([P,TU]+[U,TP]-\tfrac i2\{B,V\}\right).
\end{equation}
The real terms come from the degree-zero/three and degree-one/two products. In the imaginary terms, the two signs cancel all $TV$ and $TP$ terms, leaving $-i\{B,V\}/2$. Products of two quadratic additions first enter degree four, so there are no $U^2$, $UV$ or $V^2$ terms here. For zero-weight words each displayed term has interval width at most three: a nearest-neighbor commutator enlarges an onsite word or endpoint-bond word by at most one site, and $B$ uses only incident bonds.

The finite calculation checks \eqref{eq:complexvariation}, support and witness annihilation on all 336 real and imaginary coordinate directions of this zero-weight subspace. This is a convenient \emph{superspace}: individual directions need not satisfy scalar-$Q_2$ feasibility, and 336 is not the dimension of the feasible minimizer manifold. The arbitrary-real/complex conclusion uses \eqref{eq:complexdistance}--\eqref{eq:complexvariation} and linearity, not a formal claim inferred from that count.

Thus every minimizing representative has the same nonzero value in \eqref{eq:nonzero}. A Hermitian cubic seed $D$ changes $Q_3$ by $\sum_{j,a}\{P_j^a,D_{j,a}\}$. If each seed occupies an origin-containing interval of width at most three, its loss change lies in \eqref{eq:ann}'s space. The nonzero value cannot be canceled. The argument also excludes the larger class of arbitrary width-three loss repairs, whether or not they arise from such seeds.

The witness has coefficient $\ell^1$ norm $241$. Since $K_4=i[H,Q_3]/8$, normalized Pauli trace duality gives
\begin{equation}\label{eq:K4lower}
 \norm{K_4}_\infty\ge\frac{35}{493568}.
\end{equation}
This is a Taylor-coefficient lower bound in the specified class, not an all-temperature bound on $K(t)$.

\subsection{Constructive upper bound}
Every word $w$ of $Q_3^{C_*}$ has width at most four. For its real coefficient $r$, set $j=\min(\operatorname{left}(w)+1,N-2)$ and choose $a=w_j$ if $w_j\ne I$, or $a=z$ otherwise. Then $P_j^a$ commutes with $w$. Add
\begin{equation}\label{eq:repair}
 D_{j,a}\mathrel{+}=-\tfrac r2P_j^aw.
\end{equation}
This Hermitian term fits $[j-1,j+2]$, and its anticommutator with $P_j^a$ contributes $-rw$. At the literal representative $C_*$, the 99 supplied terms cancel all of $Q_3^{C_*}$, preserve the spin character and have maximum per-seed coefficient sum $7855/12288$. The same wordwise rule can be applied anew to another minimizer, choosing any origin for a scalar word; the fixed 99-term list is not asserted to repair every representative. Cubic order cannot change $Q_2$ or $E_4$. Figure~\ref{fig:defect} summarizes the finite argument.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{defect_certificate.pdf}
\caption{Finite repair certificate for the retuned eight-spin target. The altered bond joins sites 3 and 4. Every allowed width-three loss repair has zero witness value, whereas the unrepaired coefficient at every constrained quadratic optimum has value $-35/256$. A width-four seed repair cancels $Q_3$ at $C_*$. The 304 loss columns and 99 repair terms are literal finite data. Extension to every optimum uses the squared-distance and support arguments in the text; width is not final dressed jump support.}\label{fig:defect}
\end{figure}
The canonical KMS completion and protected family remain available, but the homogeneous constants $800$, $23$ and $c(t)/17$ are not assigned to this defect. The result proves neither arbitrary-disorder robustness nor nonintegrability.

\input{defect_price.tex}

\section{Verification and proof boundaries}\label{sec:evidence}
The all-size reduction, thermal projections, convergent majorants and gap transfer require written proofs. Rational Pauli arithmetic checks finite identities and endpoint inequalities. Dense binary64 calculations test actual Gibbs matrices and selected superoperators, without certifying inequalities.

A fresh replay passed the homogeneous exact, local KKT, defect, rational-bound and dense suites and the portable defect-price suite. The source-normalized charge check covers all 90 cases of \eqref{eq:gm} and its commutator, but shares the research loss recurrence. An independent binary-symplectic implementation reconstructs the new price result's physical columns and commutator pencil; the symbolic determinant was independently regenerated. Receipts bind source hashes; assertion counts are not independent experiments.

\paragraph{Fixed-target physical Lean theorem.}
At $\delta=1/16$, the formal proof defines the actual Hamiltonian, onsite matrices, first-order seeds, assignments and clipped windows. It verifies the candidate's $Q_0=48I$, $Q_1=8H$, $Q_2=(2787/128)I$, $Q_3=0$ and tracial degree-two-jet cost $1303255/589824$. For arbitrary real $C,V,D$ coefficients on those windows, scalar $Q_2$ and $[H,Q_3]=0$ imply the nonnegative square gap and universal minimum. Feasible equality holds exactly when positive-weight $C$ coordinates equal the candidate and positive-weight $V$ coordinates vanish. Original Hermitian cubic coordinates and zero-weight quadratic directions remain; affine dimensions do not follow from this statement.

The proof joins physical tensor-Pauli multiplication and adjoints, finite dressing coefficients, adjoint convolution, cyclic-trace duality and normalized-trace Parseval. Half weights and imaginary signs are explicit; the objective retains all old degree-two jets, including off-window terms. Duplicate sparse entries have proved coefficient semantics. Its rational dual uses the scalar-$Q_2$ and commutator constraints, is separate from the 33-term parameter dual and assumes no commutant-rank classification.

The accepted 96-module replay started with an empty project build tree and checked source/dependency hashes under pinned Lean 4.35.0 and mathlib. Its 50 endpoint axiom reports use only standard logical foundations. Eight negative controls reject wrong phase, seed, scalar, sign, cost and support truncation by mathematical contradictions; generated tables are checked. A separate source-and-receipt audit is not a second kernel replay.

\begin{table}[tb]
\centering\small
\begin{tabularx}{\columnwidth}{@{}>{\raggedright\arraybackslash}p{0.24\columnwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Evidence & Scope\\\midrule
Physical Lean & Fixed-target physical minimum, attainment and feasible equality; accepted 96-module replay, 50 endpoints and eight negative controls.\\
Exact algebra & All-real determinant and exceptional ranks; dimensions 297/1241; finite primal/dual and counterexample certificates.\\
Written analysis & All-size clipping, analytic Gibbs coefficient, thermal bounds and imported auxiliary-gap transfer.\\
Historical formal & Twelve-module DRE8 data slice; separate 43-module unchanged $6N$ XX packet with external Poincar\'e premise.\\\bottomrule
\end{tabularx}
\caption{Proof scope. The accepted kernel replay, source/receipt audits and exact-computational checks are distinct evidence layers.}\label{tab:scope}
\end{table}

Subtraction of $407485/196608$ is checked arithmetic, not a new Lean proof of baseline optimality; division by $48$ does not formalize the analytic Gibbs projection. The historical XX packet's $E\le54Nt^4$ and $E/a_\rho\le12t^4$ bounds for $N\ge2$, $0\le t\le1/10$ are distinct from the present $12N$ XXZ bounds. The omitted historical checks tree was not reconstructed. The results do not establish an intrinsic locality optimum, strictly supported dressed jumps, rapid mixing, finite-temperature preparation advantage or a general disorder law. Some prior internal work is available only as summaries, leaving overlap on exact-support obstruction, volume-uniform localization and intrinsic completely positive tail metrics unresolved; no exhaustive-priority or whole-paper-formalization claim is made. External mathematical review of the written all-size, all-minimizer and physical transfer arguments remains necessary.

\section{Discussion}
Local seed counterterms trade larger leading assigned leakage for coherent cancellation. The homogeneous XXZ cubic loss aligns with a known open-chain charge. At the fixed defect, baseline-optimal quadratic seeds require width-four cubic repair; retaining scalar $Q_2$ with free scalar value and imposing $[H_\delta,Q_3]=0$ in three-site windows costs the additional leading coefficient $2525/18432$. The all-real central formula retains a positive exact-cancellation price near the integrable parameter, whereas fixed commutator-residual tolerances behave continuously.

The scalar-$Q_2$ constraint gives linear cancellation equations with a diagonal nonnegative objective, while the protected block retains a known relaxation component. Commuting but nonscalar $Q_2$, other rate splits, larger windows and different assignments may improve the tradeoff. An explicit optimum and repair criterion for those broader classes remain open.

The contribution is the specified seed realization and its certified constrained optima. Table~\ref{tab:scope} separates the evidence from the unresolved broader questions.

\flushcolsend
\section{Research method and contributions}
Mark Gladden directed the research and manuscript project at EQP AI. OpenAI models contributed substantively to mathematical exploration, derivations, proof drafts, verification code, literature comparison, criticism, formalization and writing. These internal computational and AI checks are not external human peer review. No candidate-specific claim is made that the human author independently derived or checked every mathematical argument. The analytic results outside the stated formal scope have not been independently validated by an external mathematical referee.

\section*{Acknowledgments and availability}
The author acknowledges prior work and the contributors to Lean, mathlib and scientific software. Citation implies neither participation nor endorsement. The package supplies editable LaTeX, vector figures, exact data, code and formal-scope documentation. Packet-root \path{REPRODUCE.md} gives copy-first commands for fast science replay, separate determinant regeneration, fresh pinned physical Lean build and origin-cost audit; Appendix~\ref{app:defectdata} lists entry points. The canonical lineage is preserved separately. A stable versioned public evidence release, a citable public location for the DRE5 companion report, reuse-license selection and independent external review remain outstanding. The package is private and unreleased; publication readiness is conditional on these unresolved release requirements. The eqp.ai author link is not an evidence-deposition link.

\clearpage\raggedcolsend\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\input{appendices.tex}
\setlength{\bibsep}{2pt plus 0.3pt}
\begingroup
\interlinepenalty=10000
\bibliographystyle{unsrtnat}
\bibliography{references}
\endgroup
\end{document}

%% file: defect_price.tex
\section{Three-site cancellation price}\label{sec:price}
The width obstruction in Theorem~\ref{thm:defect} fixes the quadratic cost at its scalar-$Q_2$ minimum. We now allow that cost to increase, while keeping both quadratic and cubic seeds in the original centered three-site windows. This gives a second way to suppress the coherent term, complementary to the width-four repair.

Let
\begin{equation}\label{eq:Hdelta}
 H_\delta=H_{1/8}+\delta Z_3Z_4,\qquad N=8.
\end{equation}
Recompute $B$ from $H_\delta$. The corrected seed is
\begin{equation}\label{eq:complexseed}
 P\pm tB/2+t^2(C\pm iV)+t^3D,
\end{equation}
with $C,V,D$ Hermitian on $[j-1,j+1]\cap[0,7]$. The protected half, half weights and bond assignments are unchanged. The scalar value of $Q_2$ is free; only its nonscalar coefficients are constrained. We call $[H_\delta,Q_3]=0$ the coherent cancellation constraint. The scalar-$Q_3$ condition is stronger.

\begin{theorem}[Attained three-site cancellation price]\label{thm:price}
In the class \eqref{eq:complexseed}, subject to scalar $Q_2$ and $[H_\delta,Q_3]=0$, the minimum of $E_4-E_{\rm base}$ for every real $\delta\ne0$ is
\begin{equation}\label{eq:price}
 \Delta E_4(\delta)=\frac{35}{256}+\frac{\delta}{288}
                       +\frac{\delta^2}{72}.
\end{equation}
The scalar value of $Q_2$ is unrestricted. The baseline and total costs are
\begin{align}
 E_{\rm base}(\delta)&=\frac{33165}{16384}+\frac{1901\delta}{3072}
                         +\frac{1901\delta^2}{768},\label{eq:baselinepoly}\\
 E_{\rm min}(\delta)&=E_{\rm base}(\delta)+\Delta E_4(\delta).\nonumber
\end{align}
A rational-polynomial family of three-site seeds attains the minimum with $V=0$ and $Q_3=0$. Retaining scalar $Q_2$, the stronger scalar-$Q_3$ condition has the same price formula for every real $\delta$, including zero. Retaining scalar $Q_2$ and requiring $[H_\delta,Q_3]=0$ instead, the price is zero at $\delta=0$.

For the original target $\delta=1/16$,
\begin{align}
 \Delta E_4&=\frac{2525}{18432},&
 E_{\rm min}&=\frac{1303255}{589824},\label{eq:targetprice}\\
 (E/a_\rho)_4&=\frac{1303255}{28311552},&
 Q_2&=\frac{2787}{128}I.\nonumber
\end{align}
The scalar $Q_2$ value in the last display describes the supplied representative, not an additional feasibility requirement.
\end{theorem}
At $\delta=1/16$, the excess relative to the scalar-$Q_2$ baseline coefficient is exactly $16160/244491\approx6.61\%$. The leading coefficient of $E/a_\rho$ increases by $2525/884736\approx0.00285396$, using $a_\rho(0)=48$. These are leading-coefficient comparisons, not finite-temperature penalties.

The proof is exact computer-assisted algebra with a written full-class reduction. The symbolic rank classification and the all-real parameter extension are not Lean theorems. The formal scope of the fixed target is stated separately in Section~\ref{sec:evidence}.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{central_price_jump.pdf}
\caption{Jump illustration for the eight-site central defect, retaining scalar $Q_2$ and $[H_\delta,Q_3]=0$. The marker at $\delta=1/16$ uses the exact value $2525/18432$. The curve illustrates the jump; its coefficients are certified algebraically. The nonzero-defect curve approaches $35/256$, while the homogeneous optimum is zero; the open circle is excluded. Any fixed positive tolerance on $[H_\delta,Q_3]$, in a fixed norm on the eight-site operator space, accepts zero-excess continuations near zero. This is not a finite-temperature Gibbs-error bound.}\label{fig:jump}
\end{figure}

\subsection{Quadratic geometry and a local attaining seed}
Let $c_0(\delta)$ be the scalar-$Q_2$ optimizer obtained by the diagonal construction in Appendix~\ref{app:defectdata}. For a quadratic coordinate $v=(j,a,w)$, retain the weight $W_v\in\{0,1,2\}$ in \eqref{eq:objective}. At any scalar-$Q_2$ feasible point,
\begin{equation}\label{eq:relativeobjective}
 E_4(C,V)-E_{\rm base}=\frac12\sum_v W_v
       \bigl((c_v-c_{0v})^2+v_v^2\bigr).
\end{equation}
No positive-definiteness assumption is needed; the zero weights remain in the feasible set. The total dimension of the real $C,V$ coefficient space is
\begin{equation}
 2\cdot3(2\cdot16+6\cdot64)=2496.
\end{equation}
There are 168 zero-weight coordinates in each of $C$ and $V$.

Write $J_b^x=J_b^y=1/2$ and $J_b^z=1/8+\delta\mathbf1_{b=3}$. For $j=1,\ldots,6$, set $\kappa_j=(7-2j)/12$. Our candidate has coefficients $c^*=c_0+x$, with corresponding Hermitian seed $C^*$ and $V^*=0$. The displacement $x$ changes only the following positive-weight slots, for $a\ne b$,
\begin{align}
 x_{j,a;abb}&=\kappa_jJ_{j-1}^{a}J_j^{b},\label{eq:primalx}\\
 x_{j,a;bba}&=-\kappa_jJ_{j-1}^{b}J_j^{a}.\nonumber
\end{align}
The letters occupy $j-1,j,j+1$. They anticommute with $P_j^a$, so these changes preserve $Q_2$. All zero-weight entries of $x$ are set to zero. Each of these 72 listed slots has $W_v=2$, although its coefficient can vanish at special parameters. Summing their squares over $a\ne b$ gives
\begin{equation}\label{eq:primalcost}
 \frac12\sum_vW_vx_v^2=\sum_{j=1}^{6}\kappa_j^2
 \left(\tfrac14+(J_{j-1}^z)^2+(J_j^z)^2\right).
\end{equation}
At zero defect this sum is $35/256$. Only the $j=3,4$ weights change with $\delta$, and both have $\kappa_j^2=1/144$, giving exactly \eqref{eq:price}.

With $T=-\ad_{H_\delta}/4$, the physical cubic-loss variation is
\begin{align}
 L_{j,a}(C,V,D)={}&[P,T(C)]+[C,T(P)]\nonumber\\
                 &-\tfrac i2\{B,V\}+\{P,D\}.\label{eq:fullvariation}
\end{align}
The half weights in the actual adjoint-convolution expansion are essential to the imaginary term's sign and factor. Every width-at-most-three Hermitian word lies in the cubic loss image: choose a covering centered window and an onsite $P$ commuting with the word $w$, then $D=Pw/2$ gives $\{P,D\}=w$. The image has dimension
\begin{equation}\label{eq:Ddim}
 1+8\cdot3+7\cdot9+6\cdot36=304.
\end{equation}
Exact polynomial evaluation shows that $C^*$ removes every width-four word of $Q_3$. The wordwise cubic rule defines $D^*$ for the remaining terms, giving the full attaining candidate $(C^*,0,D^*)$ with $Q_3(C^*,0,D^*)=0$. At $\delta=1/16$ its cubic repair uses 39 nonzero loss-image words. The certificate supplies the complete rational-polynomial coefficients, not just this count.

\subsection{A full-class polynomial dual}
The supplied functional $\Lambda_\delta$ has 33 width-four Pauli terms, with coefficients affine in $\delta$. Each word is invariant under global $\pi$ spin rotations and even under ordinary transpose. Exact coefficientwise arithmetic in $\mathbb Q[\delta]$ establishes
\begin{align}
 \Lambda_\delta(L_v^{C})&=W_vx_v,&
 \Lambda_\delta(L_v^{V})&=0,\label{eq:polynomialKKT}\\
 \Lambda_\delta(L_w^{D})&=0&&\text{for every cubic image word}.\nonumber
\end{align}
All 2496 quadratic columns and all 304 cubic image columns are included. No symmetry restriction is imposed on a competitor. The finite polynomial identities extend to arbitrary real coefficients by linearity; they are not inferred from interpolation or numerical optimization.

For a scalar-$Q_2$, scalar-$Q_3$ feasible competitor $(C,V,D)$, the dual vanishes on $Q_3(C,V,D)-Q_3(C^*,0,D^*)$. By \eqref{eq:polynomialKKT} this gives $\sum_vW_vx_v(c_v-c_v^*)=0$. Combining it with \eqref{eq:relativeobjective} yields
\begin{equation}\label{eq:newgap}
 E_4(C,V)-E_4(C^*,0)=\frac12\sum_vW_v
   \bigl((c_v-c_v^*)^2+v_v^2\bigr).
\end{equation}
This proves the scalar-$Q_3$ assertion of Theorem~\ref{thm:price}. It remains to justify the same dual identity under the weaker coherent condition.

\subsection{The projected commutant and all real defect strengths}
Let $\mathcal V_4$ be the real space of Hermitian Pauli sums of interval width at most four that are globally $\pi$-invariant and transpose-even. It has dimension 160. The coefficient matrix of $Q\mapsto[H_\delta,Q]/i$ on this space is an explicitly reconstructed $384\times160$ rational pencil. One $158\times158$ minor has determinant
\begin{align}
 d(\delta)={}&-\frac{98175796875}{2^{160}}\delta
 (8\delta-3)^2(8\delta+1)^{11}(8\delta+5)^2\nonumber\\
 &\times(16\delta-13)(64\delta^2+32\delta-13)\nonumber\\
 &\times(200\delta^2+187\delta+317).\label{eq:minor}
\end{align}
The full row and column lists are retained. Its identity was computed symbolically and independently regenerated. In particular it is nonzero for $0<\delta\le1/8$.

To extend beyond that interval, the only possible additional real exceptions are
\begin{equation}\label{eq:exceptions}
 -\tfrac18,\quad-\tfrac58,\quad\tfrac38,\quad\tfrac{13}{16},
 \quad\tfrac{-2+\sqrt{17}}8,\quad\tfrac{-2-\sqrt{17}}8.
\end{equation}
The last quadratic in \eqref{eq:minor} has discriminant $-218631$. Exact rank computations at the four rational values and over $\mathbb Q(\sqrt{17})$ at the other two give rank 158. Nonzero minors and exact field values are supplied. Independent binary-symplectic multiplication reconstructs the pencil without using the original Pauli product table. Thus the rank is 158 for every real $\delta\ne0$. Since $I,H_\delta$ are independent kernel elements,
\begin{equation}\label{eq:commutant}
 \ker(\ad_{H_\delta}|_{\mathcal V_4})
      =\operatorname{span}_{\mathbb R}\{I,H_\delta\}\quad(\delta\ne0).
\end{equation}
This is a projected-sector statement; the full width-four commutant also contains total $Z$ and is not claimed to be two-dimensional.

For arbitrary coherent-feasible $Q_3$, average its global $\pi$ conjugates and then apply $(Q+Q^T)/2$. This preserves width and commutation because $H_\delta$ is invariant and real, and $[H,Q^T]=-[H,Q]^T$. The projected loss belongs to $\mathcal V_4$. The dual reads only retained coefficients, so \eqref{eq:commutant} implies
\begin{equation}
 \Lambda_\delta(Q_3)=\Lambda_\delta(\alpha I+\beta H_\delta)=0.
\end{equation}
Consequently \eqref{eq:newgap} holds for every coherent-feasible competitor. This proves the full coherent assertion without assuming that the optimizer itself is symmetric.

\subsection{Minimizers and the singular limit}
For the fixed target, \eqref{eq:newgap} shows that every minimizer fixes all 2160 positive-weight real and imaginary quadratic coordinates. The remaining coordinates must still satisfy the original linear feasibility equations. Exact ranks give a 343-dimensional equality image on the 336 zero-weight quadratic coordinates plus the 304 cubic loss coordinates. Hence the optimum set is an affine space of dimension $640-343=297$ in this image model. Original Hermitian cubic seeds add the $1248-304=944$ dimensional kernel of the loss map, giving dimension 1241. Allowing opposite imaginary cubic seeds would add another 1248 flat coordinates; those are not included in our class or count.

At zero defect the rank of the projected pencil is 157, and the established fourth charge provides the extra commuting direction. An exact homogeneous zero-cost reference has $Q_3=H_4^{\rm GM}/3+(443/384)H+(95/3072)I$. Its scalar $Q_2$ differs from that of the clean polynomial representative, which is allowed. Together with \eqref{eq:relativeobjective}, it proves the zero coherent price at $\delta=0$. Thus
\begin{equation}\label{eq:jump}
 \lim_{\delta\to0,\,\delta\ne0}\Delta E_4(\delta)=35/256,
 \qquad \Delta E_4(0)=0.
\end{equation}
This is a discontinuity of an exact coefficient constraint, not a thermodynamic transition. To define the finite-tolerance comparison, let $C_{\rm hom},D_{\rm hom}$ be homogeneous attaining seeds, and let $C_0(\delta)$ denote the seed with coefficients $c_0(\delta)$. Set
\begin{equation}\label{eq:continuation}
 C_\delta=C_0(\delta)+\bigl(C_{\rm hom}-C_0(0)\bigr),
 \quad V=0,\quad D=D_{\rm hom}.
\end{equation}
The fixed offset has only zero-weight coordinates. Its homogeneous scalar-$Q_2$ constraint depends only on the onsite $P$, so the offset remains feasible for every $\delta$ and \eqref{eq:relativeobjective} gives zero excess. Continuity gives $[H_\delta,Q_3(C_\delta,0,D_{\rm hom})]\to0$ in any fixed finite-dimensional norm on the eight-site operator space. Hence every fixed positive tolerance on this residual accepts zero-excess seeds sufficiently near zero. This is not a statement about finite-temperature Gibbs error or state-preparation accuracy.

The clean target costs by origin are
\begin{equation}
 \left(0,\tfrac{25}{512},\tfrac9{512},\tfrac{77}{36864},
 \tfrac{77}{36864},\tfrac9{512},\tfrac{25}{512},0\right).
\end{equation}
The square-gap identity fixes this origin-by-origin excess distribution for every minimizer, not just the clean representative. The necessary positive-cost changes extend across all six interior origins, with the largest contributions away from the defect. This finite-chain fact alone is not an all-volume locality theorem.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{repair_cost_origins.pdf}
\caption{Origin-by-origin quadratic excess in every $\delta=1/16$ minimizer. The total is $2525/18432$. The changed bond is central, but the cost is spread across the interior and is largest near the ends. These are fixed eight-site data.}\label{fig:origins}
\end{figure}

\section{Movable and separated defects}\label{sec:variants}
Full-class exact certificates for a single $1/16$ defect at each bond of the eight-site chain give, in bond order $0,\ldots,6$,
\begin{equation}\label{eq:moving}
 \left(\tfrac{7835}{55936},\tfrac{575305}{4073472},
 \tfrac{562345}{4073472},\tfrac{2525}{18432},
 \tfrac{562345}{4073472},\tfrac{575305}{4073472},
 \tfrac{7835}{55936}\right).
\end{equation}
The two tested defect sets $\{1,5\}$ and $\{0,6\}$ give $1345/9216$ and $2645/18432$. Every value is a separate attained primal/dual certificate, rather than a fitted estimate. Additional sizes $N=5,6,7,9,10$ and central strengths $1/32,1/64$ are supplied as bounded evidence.

These cases suggest a useful candidate formula. For interior origins set
\begin{align}
 w_j&=\tfrac14+z_{j-1}^2+z_j^2,&
 \mu&=\frac{\sum_{j=1}^{N-2}jw_j}{\sum_{j=1}^{N-2}w_j},\nonumber\\
 \mathcal V(z)&=\frac1{36}\left(\sum_{j=1}^{N-2}j^2w_j-
           \frac{(\sum_{j=1}^{N-2}jw_j)^2}{\sum_{j=1}^{N-2}w_j}\right).
 \label{eq:variance}
\end{align}
The tested positive-cost coordinates match \eqref{eq:primalx} with $\kappa_j=(\mu-j)/6$, and their prices match $\mathcal V(z)$ in the nonzero-defect cases just specified. For even central defects the candidate simplifies to $(N-2)((N-2)^2-1)/1536+\delta/288+\delta^2/72$.

An unrestricted law is false. For $N=4$ with central $\delta=1/16$, the exact coherent excess is zero, while \eqref{eq:variance} gives $77/18432$. For $N=8$ with every $z_b=3/16$, the chain remains homogeneous: its coherent excess is zero, while \eqref{eq:variance} gives $1435/9216$. Both counterexamples have full exact certificates. The open question is whether a suitable version holds for $N\ge5$ with no extra conserved loss in the projected width-four sector. A general candidate construction and full-class certificate would still be needed; the commutant condition or finite agreement alone does not prove the formula.

For every fixed repaired target, the finite exponential dressing is analytic. Writing $H$ for its actual target Hamiltonian, we have $Q_0=6NI$, $Q_1=8H$, scalar $Q_2$ and $[H,Q_3]=0$. Equation~\eqref{eq:completion} therefore gives $K(t)=O(t^5)$. No nonzero fifth-order coefficient is asserted for every minimizer or every higher-order completion. The homogeneous uniform constants, temperature rectangle, every-bond bounds and imported gap are not automatically transferred to these defect seeds.

%% file: appendices.tex
\section{Explicit homogeneous seed coefficients}\label{app:seeds}
Let $J_x=J_y=1/2$, $J_z=\eta$, and for each axis $a$ let $b,c$ denote the other two axes. Write $p_a=J_bJ_c$. At the endpoints,
\begin{equation}\label{eq:Cend}
 C_{0,a}=\frac{13}{4}p_aP_1^a,\qquad C_{N-1,a}=\frac{13}{4}p_aP_{N-2}^a.
\end{equation}
At an interior origin $1\le j\le N-2$, a word such as $(abb)$ means $P_{j-1}^aP_j^bP_{j+1}^b$. Set
\begin{equation}\label{eq:Cexplicit}
 C_{j,a}=-\frac{J_a^2}{6}(aaa)-\sum_{b\ne a}\frac{5J_b^2}{12}(bab)
 +\sum_{b\ne a}\frac{J_aJ_b}{8}\bigl((abb)+(bba)\bigr)
 +p_a\bigl(c_LP_{j-1}^a+c_RP_{j+1}^a\bigr),
\end{equation}
where $c_L=-1/4$ at $j=1$ and $3/2$ otherwise; $c_R=-1/4$ at $j=N-2$ and $3/2$ otherwise. The third-order coefficients are
\begin{equation}
 r_{xy}=\frac7{32}+\frac{29\eta^2}{24},\qquad
 r_z=\frac56\eta(1+\eta^2),\qquad
 r_b=\frac38\eta(4\eta^2-1),\qquad
 r_2=\frac{23\eta}{12}.
\end{equation}
At either endpoint, put $D_{j,a}=(r_{xy}/2)P_{\rm neighbor}^a$ for $a=x,y$, and $D_{j,z}=(r_z/2)P_{\rm neighbor}^z$. At an interior origin,
\begin{equation}\label{eq:Dexplicit}
 D_{j,a}=\frac{r_2}{6}\sum_{b=x,y,z}P_{j-1}^bP_j^aP_{j+1}^b
 +\one_{a=z}\frac{r_b}{4}
 \left(\one_{j\ge2}Z_{j-1}+\one_{j\le N-3}Z_{j+1}\right).
\end{equation}
These expressions are polynomial and defined also at $\eta=0$. They reproduce the earlier XX coefficients there. Their anticommutator contribution to $Q_3$ is
\begin{align}
 R=\sum_{j,a}\{P_j^a,D_{j,a}\}
 ={}&r_{xy}\sum_{b\in\{0,N-2\}}(X_bX_{b+1}+Y_bY_{b+1})
 +r_z\sum_{b\in\{0,N-2\}}Z_bZ_{b+1}\nonumber\\
 &+r_b\sum_{b=1}^{N-3}Z_bZ_{b+1}
 +r_2\sum_{j=0}^{N-3}\sum_aP_j^aP_{j+2}^a.
\end{align}
Each distance-two word receives three equal contributions, one for each axis at its middle origin. Each nonedge $ZZ$ word receives the two indicated contributions. This directly checks the cubic seed's loss effect.

For $e=|\eta|\le1/8$, Pauli coefficient sums, which bound operator norm, give
\begin{equation}
 \norm{C_{j,x/y}}\le\frac5{24}+\frac{13e}{8}+\frac{5e^2}{12},\qquad
 \norm{C_{j,z}}\le\frac{23}{24}+\frac e4+\frac{e^2}{6}\le\frac{127}{128}.
\end{equation}
Endpoint values are also below one. For the interior $D$, an envelope is $23e/24+3e/16<1/4$, and the endpoint bound is also below $1/4$. Thus the sufficient estimates $\norm C\le1$, $\norm D\le1/4$ used in Section~\ref{sec:bounds} hold throughout its rectangle. They are not exact operator norms.

For the displayed $C$ alone, omitting $D$, the coefficient of $X_0I_1Z_2Y_3$ in $[H_\eta,Q_3^C]$ is $23i\eta/12$. A cubic seed on an origin-containing interval of width at most two changes $Q_3$ only within width two, whose nearest-neighbor commutator has width at most three. Hence it cannot repair this four-site word when $\eta\ne0$, whereas \eqref{eq:Dexplicit} can. This homogeneous statement fixes the displayed $C$; unlike Theorem~\ref{thm:defect}, it is not an all-minimizer theorem.

\section{The Grabowski--Mathieu charge convention}\label{app:charge}
Write $p=J_xJ_yJ_z$, and for each ordered pair $a\ne b$ let $c$ be the remaining axis. In the convention used in \eqref{eq:gm},
\begin{align}\label{eq:H4}
 H_4^{\rm GM}={}&
 \sum_{j=0}^{N-4}\sum_{a\ne b}
 \left(pP_j^aP_{j+1}^bP_{j+2}^aP_{j+3}^b
 -J_a^2J_cP_j^aP_{j+1}^bP_{j+2}^bP_{j+3}^a\right)\nonumber\\
 &+p\sum_{j=0}^{N-3}\sum_aP_j^aP_{j+2}^a
 +\sum_{j=0}^{N-2}\sum_aJ_a^3P_j^aP_{j+1}^a\nonumber\\
 &+\sum_{j\in\{0,N-2\}}\sum_aJ_a\left(\sum_{b\ne a}J_b^2\right)P_j^aP_{j+1}^a.
\end{align}
This is the polynomial expansion of the rescaled-spin construction in Ref.~\cite[Eq.~(3.4), Sec.~5.3, Eqs.~(5.13)--(5.14)]{GrabowskiMathieu1995}, with the two open-boundary terms of Ref.~\cite[Sec.~5, Eqs.~(5.3)--(5.4)]{GrabowskiMathieu1996}. The pinned preprints are hep-th/9411045v1 and hep-th/9604079v2. The relevant formula locations are PDF page 37 in the former and PDF page 21 in the latter. The polynomial form avoids division by vanishing couplings or square-root branch choices at $\eta\le0$. Dropping the last line changes the open-chain conservation identity.

The accompanying charge verifier constructs \eqref{eq:H4} independently of the loss formula, then compares it with the candidate's sparse loss recurrence. It checks both \eqref{eq:gm} and $[H_\eta,H_4^{\rm GM}]=0$ in each of the 90 cases. This is a source-normalized coefficient identification, not a new charge and not an independent verification of every step of the seed derivation.

\section{Finite reduction and exact verification}\label{app:finite}
Put $T=-\ad_H/4$. For the unweighted old sign, its degree-$k$ coefficient is $u_{\pm,0}=P$ and
\begin{equation}
 u_{\pm,k}=\frac{T^kP}{k!}\pm\frac{T^{k-1}B}{2(k-1)!}\quad(k\ge1).
\end{equation}
In the corrected block add $T^{k-2}C/(k-2)!$ when $k\ge2$, and $T^{k-3}D/(k-3)!$ when $k\ge3$. Form the loss coefficient by convolving $u_m^\dagger u_{k-m}$ and applying the half rate to each block. All multiplication and adjoints are exact in the Gaussian-rational Pauli algebra.

\begin{lemma}[Clipped local coefficient representative]\label{lem:clipping}
Let $w\ne I$ be a Pauli word with minimal containing interval $[a,b]$ in an $N$-site chain, $N\ge4$. For any coefficient occurring in \eqref{eq:loss}--\eqref{eq:gm}, $[H,Q_3]$, or $[H,H_4^{\rm GM}]$, words of width greater than five have zero coefficient. For $b-a+1\le5$, set
\begin{equation}\label{eq:clip}
 L=\max(0,a-8),\qquad U=\min(N-1,b+8),\qquad n=U-L+1.
\end{equation}
Restrict to the chain $[L,U]$, translate its sites by $-L$, use the same couplings, and apply the ordinary endpoint and near-endpoint seed rules on this $n$-site chain. Then $4\le n\le21$, and the coefficient of the translated word is unchanged. True endpoints inside $[L,U]$ retain their endpoint flags; no artificial endpoint affects the coefficient.
\end{lemma}
\begin{proof}
Give a seed monomial its temperature degree as a budget: $P$ has degree zero, $B$ degree one, $C$ degree two, and $D$ degree three. Each displayed seed monomial has an origin-containing hull of at most that many bonds. A nonzero commutator with one nearest-neighbor bond adds at most one bond to this hull. In a loss product both factors have the same origin, so their two hulls overlap there and their bond budgets add. Thus a degree-$d$ loss monomial has an origin-containing hull of at most $d$ bonds, and one further Hamiltonian commutator adds at most one. Its width is at most $d+1$ (at most five after the commutator), even if multiplication cancels some support sites.

Consequently any origin capable of producing $w$ lies in $[a-4,b+4]\cap[0,N-1]$. Its entire bond history lies within four sites of that origin. The only additional nontranslation-invariant information is whether the \emph{seed origin} is an endpoint or adjacent to one, as specified in Appendix~\ref{app:seeds}. These flags are read at the original seed, not at sites subsequently reached by commutators.

If $L>0$, every contributing origin is at least four sites to its right. Its radius-four history may reach site $L$, but cannot use the deleted bond $\{L-1,L\}$, whose other endpoint is at distance at least five. The artificial endpoint and its adjacent-site seed rule are therefore too far away to alter a contributing seed. Origins at which those rules do change are outside the contributing-origin interval and cannot produce $w$. The right cut is identical. If $L=0$ or $U=N-1$, the corresponding real end and all relevant flags are preserved, including the short-chain cases where both ends matter.

For the charge expression, anchor each density of \eqref{eq:H4} at its leftmost site. Its hull has at most three bonds; a subsequent commutator adds at most one. Its only exceptional flags select the two endpoint bonds. The same radius-four argument retains every contributing density and bond history, whereas any new endpoint density is at least seven sites from $[a,b]$ and cannot reach $w$. The $H$ term has still smaller dependence. Finally, \eqref{eq:clip} has length at most $5+16=21$ and at least $\min(N,9)\ge4$. This proves the stated mapping to an actual checked chain, without extending a chain or inventing a boundary rule.
\end{proof}

The scalar coefficient is checked directly, rather than assigned a fictitious support. Write $\tau=2^{-N}\Tr$, let $\|\cdot\|_2$ be its Hilbert--Schmidt norm, and put $L_j=[h_{j-1},P]$, $R_j=[h_j,P]$. For the uncorrected two half-blocks, the degree-two scalar contribution at $(j,a)$ is
\begin{equation}
 4\|TP\|_2^2+\tfrac12\|B\|_2^2
 =\tfrac38\bigl(\|L_j\|_2^2+\|R_j\|_2^2\bigr).
\end{equation}
Here the incident-bond Pauli words are orthogonal. Summing over both ends of each bond and all three axes gives $6\sum_aJ_a^2=3+6\eta^2$ per bond. The $C$ increment has scalar coefficient $2\tau(PC)=0$. The uncorrected paired scalar loss is even in $t$ by trace cyclicity: its summed form is twice the sum of the squared norms of the dressed $P$ and $tB/2$, each even. The $C$ contribution to $Q_3$ is $[P,TC]+[C,TP]$, hence traceless; the $D$ contribution is $\{P,D\}$, with $\tau(PD)=0$ by the displayed words. Thus
\begin{equation}
 \tau Q_0=6N,\quad \tau Q_1=\tau Q_3=0,\quad
 \tau Q_2=(3+6\eta^2)(N-1).
\end{equation}
The charge and Hamiltonian have zero scalar coefficient, and every commutator does by trace cyclicity. These direct calculations cover all scalar identities.
The seed recurrence gives degree at most $k$ in $\eta$ for $Q_k$ and at most four for $[H,Q_3]$. The explicit charge is degree at most three. Five values,
\begin{equation}
 \eta\in\{-1/8,-1/16,0,1/16,1/8\},
\end{equation}
therefore determine the required polynomials. Exact zero residuals on the resulting 90 cases, together with the spatial argument, establish the homogeneous identities for all $N\ge4$ and real $\eta$. Lemma~\ref{lem:clipping} supplies the spatial step and polynomial interpolation supplies the parameter step. This computer-assisted proof is not a Lean theorem; a dense numerical grid alone would supply neither step.

For $Q_2$, direct collection gives the uncorrected loss coefficient
\begin{equation}
 (3+6\eta^2)(N-1)I
 -6\sum_{b=0}^{N-2}\sum_aJ_{a'}J_{a''}P_b^aP_{b+1}^a
 +2\sum_{j=0}^{N-3}\sum_aJ_a^2P_j^aP_{j+2}^a,
\end{equation}
where $a',a''$ are the other axes. Anticommutators with both the endpoint and interior formulas \eqref{eq:Cend}--\eqref{eq:Cexplicit} cancel the nonscalar terms. In particular, on an edge equal-axis bond the endpoint contribution $(13/2)p_a$ and its adjacent-origin contribution $-(1/2)p_a$ sum to $6p_a$. For the KKT check, each column is indexed by an origin, an axis and every Pauli word in its clipped window (16 patterns at an endpoint, 64 otherwise). The second jump coefficient uses at most two incident-bond steps. The assignments, $C$ coefficients and multiplier targets therefore have three local types on each side: endpoint $j=0,N-1$, adjacent $j=1,N-2$, and bulk $2\le j\le N-3$. At a bulk origin a two-step history can reach an end site but cannot use a missing exterior bond; the multiplier's edge-bond flag is relevant only at an adjacent origin or endpoint. For $N=4$ the two adjacent origins are neighbors, and that short-chain configuration is checked directly. For $N=5$ the sole bulk origin sees both end sites; the same budget argument applies. All larger bulk columns are translates of these local patterns. The exact checks on $N=4,\ldots,12$ therefore contain every type, not merely a sample of large volumes. The stationarity equations have degree at most two in $\eta$, and the cost degree at most four, so the same five parameter values suffice. There are two endpoint origins, two adjacent origins and $N-4$ bulk origins; the displayed per-origin costs sum with precisely these multiplicities.

At $\eta=0$, the per-origin $E_4$ contributions are $5/128$ for each endpoint, $307/1536$ for each adjacent site, and $257/768$ for every remaining site. There are two of each exceptional type and $N-4$ bulk sites, giving $(257N-661)/768$. For general $\eta$, the per-origin contributions are
\begin{align}
 e_{\rm end}&=\frac5{128}+\frac5{16}\eta^2,\nonumber\\
 e_{\rm near}&=\frac{307}{1536}+\frac{89}{64}\eta^2+\frac5{24}\eta^4,\label{eq:localdensity}\\
 e_{\rm bulk}&=\frac{257}{768}+\frac{79}{32}\eta^2+\frac5{24}\eta^4.\nonumber
\end{align}
Their sum is \eqref{eq:E4}. The exact figure-data verifier checks these identities with rational arithmetic before plotting.

\section{Literal defect witness and norm bound}\label{app:witness}
Write an anti-Hermitian operator as $i\sum_w y_ww$ in the Hermitian Pauli basis, with real $y_w$. The functional is $\Lambda=\sum_w\lambda_wy_w$, with the nonzero entries below. Words run from site $0$ to site $7$.
\begin{center}
\begin{tabular}{lr@{\hspace{2em}}lr@{\hspace{2em}}lr}
\toprule
Word&Weight&Word&Weight&Word&Weight\\\midrule
$IIIIIXYZ$&4&$IIIIIXZY$&1&$IIIIIYXZ$&4\\
$IIIIIYZX$&$-1$&$IIIIIZXY$&4&$IIIIIZYX$&$-4$\\
$IIIIXIYZ$&60&$IIIIXYIZ$&$-8$&$IIIIXYZI$&16\\
$IIIIXZIY$&$-8$&$IIIIXZYI$&4&$IIIIYIXZ$&60\\
$IIIIYXZI$&8&$IIIIZXYI$&8&$IIIXIYZI$&30\\
$IIIXYZII$&8&$IIIXZYII$&2&$IIIYIXZI$&$-3$\\
$IIIZIXYI$&$-8$&&&&\\\bottomrule
\end{tabular}
\end{center}
Every width-at-most-three word is represented by embedding one of the $4^3$ patterns in each of the six three-site intervals, then removing duplicates. Shorter-support words and identity are included, giving 304 distinct columns. Direct exact multiplication with \eqref{eq:defect} yields \eqref{eq:ann} on every column. At the specified optimizer, the same functional yields $-35/256$. Its weight sum is $241$. Each Pauli coefficient of a Hermitian $A$ is $2^{-8}\Tr(wA)$, of absolute value at most $\norm A_\infty$. Applying this to $K_4=i[H,Q_3]/8$ gives $241\norm{K_4}\ge35/2048$, proving \eqref{eq:K4lower}.

The finite Lean representation clears denominators: $H$ is scaled by $16$, $Q_3$ by $6144$, and the witness commutator is $-13440$. Dividing by $16\cdot6144$ gives $-35/256$. The repair list is scaled by $12288$ and has 99 literal terms. These arithmetic translations were checked as finite data in the historical endpoint. The new physical bridges have a separate scope and do not retroactively change what that endpoint proved.

\section{Defect optimizer and reproducible evidence}\label{app:defectdata}
For completeness, the retuned quadratic representative can be reconstructed without a floating-point optimizer. Enumerate all Pauli words $w$ on every permitted correction window for each $(j,a)$. Compute $W_v,B_v,g_v,q_v$ as in \eqref{eq:objective}--\eqref{eq:KKT} using the actual defect bonds. There are $3(2\cdot4^2+6\cdot4^3)=1248$ real columns. Start with $c_v=-B_v/W_v$ when $W_v>0$, and $c_v=0$ otherwise. Group the nonzero anticommutator columns by nonscalar target $q$.

Let $r_q$ denote the required constraint value after the baseline loss, so that $\sum_{v:q_v=q}g_vc_v=r_q$. If that group contains a zero-weight column, the exact representative distributes the remaining residual $\delta_q$ across all such columns as $\Delta c_v=g_v\delta_q/\sum_{u:W_u=0}g_u^2$. In a positive-weight group set
\begin{equation}
 \lambda_q=\frac{r_q+\sum_v g_vB_v/W_v}{\sum_vg_v^2/W_v},\qquad
 c_v=\frac{g_v\lambda_q-B_v}{W_v}.
\end{equation}
All divisions here are within their stated positive-weight groups. Exact feasibility and every stationarity equation are verified afterward, rather than inferred from an optimizer status. The canonical data supply the resulting $C$, the wordwise $D$, the witness, objective and norms. Alternate minimizing representatives do not affect the obstruction for the reason in Section~\ref{sec:defect}.

The packet-root \path{REPRODUCE.md} gives prerequisites and copy-first commands. The review package separates fast certificate replay, slower symbolic regeneration and a fresh pinned Lean build:
\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Layer & Supplied files or commands & What the result establishes\\\midrule
Manuscript & \texttt{c119\_manuscript.tex}, \texttt{appendices.tex}, \texttt{references.bib}; \texttt{bash build.sh} & Editable text, two-column NewTX styling, embedded vector figures and resolved references.\\
Figure values & \path{figures/build_figures.py}; \path{figures/build_defect_price_figures.py}; exact values and receipts & Exact coefficient values, price curve and origin costs; no fitted physical law.\\
Homogeneous science & \path{replay_homogeneous.py} (packet root); \path{sources/dre8/} & Exact identities, local KKT and rational bounds; six suites include binary64 Gibbs diagnostics, not certified numerical inequalities. Written analytic reductions are separate.\\
Charge attribution & \path{sources/verify_gm_charge_identity.py} & 90 exact comparisons with the explicit prior charge convention.\\
Fast price replay & \path{science_replay/replay_postreview.py} (packet root) & Full-class primal/dual, polynomial KKT, kernel and exceptional-rank checks, independent physical controls and counterexamples; no full determinant regeneration.\\
All-real commutant & \path{science_replay/analysis/}\newline\path{symbolic_rank_minor.py}; \path{science_replay/refinement/}\newline\path{verify_all_real_closure.py} & Separate slower symbolic generic and exceptional determinant regeneration, in a disposable copy; exact parameter classification, not a Lean theorem.\\
Physical optimum & \path{formal/FINAL_REPLAY_GUIDE.md}; \path{formal/replay_final.sh} (packet root) & Fresh pinned 96-module Lean replay: fixed-target physical minimum, attainment and feasible equality theorem. The accepted receipt and manuscript review's source/receipt audit are distinct.\\
Origin costs & \path{refinement/}\newline\path{verify_origin_physical_costs.py} (packet root) & Physical per-origin excess and zero-weight mask invisibility; the all-minimizer conclusion uses the existing certified KKT gap.\\
Prior formal slice & Separate preserved twelve-module sources, build/axiom receipts and scope report & Historical literal witness, repair, KKT and zero-direction checks; separate from the new 96-module physical proof in Section~\ref{sec:evidence}.\\
DRE5 closure & \path{dre5_recovery/replay_20261109/REPLAY_GUIDE.md}; \path{dre5_recovery/closure/DRE5/}
\path{computations/} (packet root) & Recovered bulk checker, engine, selectors and 28 exact certificates; fresh bulk, independent exact and mutation replay receipts. Written all-volume lemmas remain separate.\\
Canonical lineage & Original through DRE8, unchanged; detailed pointers in \texttt{EVIDENCE\_MAP.md} & Provenance, prior proofs and deferred findings. No whole-lineage replay is claimed.\\\bottomrule
\end{tabularx}
\end{center}

\section{Earlier XX exponent theorem and source version}\label{app:lineage}
This supplementary lineage result is not used to prove the XXZ statements. For the homogeneous open XX Hamiltonian, $N\ge6$ and $0<t\le1/10$, Ref.~\cite[Theorem B, Eq.~(3); definitions in Sec.~2; proof in Secs.~3--6]{GladdenDRE5} establishes
\begin{equation}
 \frac{N-5}{72000000N}t^4\le F_N^{\rm dist}(t)\le12t^4,
 \qquad F_N^{\rm dist}(t)\ge\frac{t^4}{432000000}.
\end{equation}
Here $F_N^{\rm dist}$ is the infimum of the actual Gibbs-metric assigned ratio $E/a_\rho$ over primitive, exactly KMS-symmetric generators and their finite representations/assignments satisfying every-bond coverage \eqref{eq:coverage}. This optimizes the exponent over a broader class than Theorem~\ref{thm:optimum}; it is neither an exact coefficient result nor an XXZ lower bound. Its bulk thermal-angle lower proof is analytic, not covered by the finite Lean slice or the inherited formal upper-bound packet.

The 18 October 2026 report is unchanged at \path{sources/analytic/DRE5_REPORT.md}. Its recovered bulk checker, Pauli engine, selectors and 28 reflected inverse certificates are included at packet-root \path{dre5_recovery/closure/DRE5/computations/}. The \path{dre5_recovery/replay_20261109/REPLAY_GUIDE.md} gives commands and fresh bulk, independent exact-identity and mutation-audit receipts. The complete native executable tree is under \path{dre5_recovery/replay_20261109/native_source/}. The bulk replay reproduced the historical certificate byte-for-byte on Python 3.12.14 with SymPy 1.14.0; the historical Python was 3.13.5. These finite certificates support the report's written all-volume reduction, thermal-angle and remainder lemmas; they do not replace them or supply Lean proofs. The unchanged native source archive and provenance are retained. No public DOI or archive URL exists yet, so public versioned deposition remains necessary. The separate boundary/reset sixth-order branch is not imported here.

\section{Literal polynomial dual and exceptional parameters}\label{app:newdual}
For a Hermitian Pauli expansion $Q=\sum_wq_ww$, define $\Lambda_\delta(Q)=\sum_w(a_w+\delta b_w)q_w$ using the following table; all unlisted coefficients are zero. Words are ordered from site 0 on the left to site 7 on the right. This is a dual on $Q_3$ itself, distinct from Appendix~\ref{app:witness}'s 19-term commutator witness. Every listed word has width four and belongs to the globally invariant transpose-even sector. For the $\delta=1/16$ scalar-$Q_2$ baseline, $\Lambda(Q_{3,\rm base})=-2525/9216$, minus twice the excess price.

\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lrr@{\hspace{2em}}lrr}\toprule
Word & $a_w$ & $b_w$ & Word & $a_w$ & $b_w$\\\midrule
\texttt{IIIIXYXY} & $\frac{1}{2}$ & $0$ & \texttt{IIYXXYII} & $\frac{1}{48}$ & $\frac{1}{6}$\\
\texttt{IIIIXYYX} & $\frac{5}{48}$ & $0$ & \texttt{IIYZYZII} & $-\frac{77}{48}$ & $0$\\
\texttt{IIIIXZXZ} & $\frac{8}{3}$ & $0$ & \texttt{IIZXXZII} & $\frac{59}{4}$ & $0$\\
\texttt{IIIIXZZX} & $\frac{5}{12}$ & $0$ & \texttt{IIZYYZII} & $\frac{1}{12}$ & $0$\\
\texttt{IIIIYXXY} & $\frac{29}{48}$ & $0$ & \texttt{IXYXYIII} & $-\frac{11}{6}$ & $0$\\
\texttt{IIIIYZYZ} & $\frac{11}{3}$ & $0$ & \texttt{IXZZXIII} & $\frac{1}{4}$ & $0$\\
\texttt{IIIIYZZY} & $\frac{5}{12}$ & $0$ & \texttt{IYXXYIII} & $\frac{11}{6}$ & $0$\\
\texttt{IIIIZXXZ} & $\frac{133}{12}$ & $0$ & \texttt{IYZZYIII} & $\frac{1}{4}$ & $0$\\
\texttt{IIIIZYYZ} & $\frac{181}{12}$ & $0$ & \texttt{IZXZXIII} & $-\frac{13}{48}$ & $0$\\
\texttt{IIIXYXYI} & $\frac{107}{48}$ & $0$ & \texttt{IZYZYIII} & $-\frac{1}{16}$ & $0$\\
\texttt{IIIXYYXI} & $\frac{23}{6}$ & $0$ & \texttt{XYXYIIII} & $-\frac{5}{48}$ & $0$\\
\texttt{IIIXZXZI} & $-\frac{2}{3}$ & $0$ & \texttt{XZXZIIII} & $-\frac{5}{3}$ & $0$\\
\texttt{IIIXZZXI} & $-\frac{1}{4}$ & $0$ & \texttt{YXXYIIII} & $\frac{5}{48}$ & $0$\\
\texttt{IIIYXXYI} & $\frac{81}{16}$ & $0$ & \texttt{YZYZIIII} & $-\frac{5}{3}$ & $0$\\
\texttt{IIIYZYZI} & $\frac{1}{3}$ & $0$ & \texttt{ZXXZIIII} & $\frac{5}{12}$ & $0$\\
\texttt{IIXYYXII} & $\frac{1}{48}$ & $\frac{1}{6}$ & \texttt{ZYYZIIII} & $\frac{5}{12}$ & $0$\\
\texttt{IIXZXZII} & $-\frac{67}{48}$ & $0$ &  &  & \\
\bottomrule\end{tabular}\end{center}

The certificate checker forms $H_\delta$, incident bonds, actual dressed jets and all original centered-window coordinates. It verifies \eqref{eq:polynomialKKT}, objective evaluation and $Q_3=0$ coefficientwise in $\mathbb Q[\delta]$. Its negative control changes a positive-cost seed coefficient and rejects the corrupted physical candidate. The source and data include full $C,D$ polynomials, so the attaining witness is recoverable without running an optimizer.

The generic minor \eqref{eq:minor} is specified by explicit row and column lists of the $384\times160$ pencil. For each exceptional value in \eqref{eq:exceptions}, the supplementary certificate stores another nonzero minor, its exact determinant and the exact field used. Both algebraic roots are evaluated in $\mathbb Q(\sqrt{17})$. An independent binary-symplectic implementation checks every entry of the pencil against the original base-four implementation. The fast replay recomputes exact exceptional ranks; full determinant regeneration is available separately and is not claimed to run in that faster check.

\section{Reproduction and claim boundaries}\label{app:newrepro}
The package preserves the immutable interval milestone, independent science review, exact counterexamples and all-real closure. Both Pauli reconstructions retain the protected half, actual weights and all quadratic directions; the independent review regenerated the symbolic determinant. These are computational checks, not external human peer review. Section~\ref{sec:evidence} and the coverage ledger separate compiled physical endpoints from the parameter/rank, all-size, thermal and gap arguments and the two historical formal packets. Generic duality, an interpreted witness or module counts alone do not certify whole-paper optimization.

The canonical lineage retains the earlier arbitrary-interval XX exact-support obstruction, two-spin optimum, operational leakage interpretations, finite disconnected-support certificates, moderate-temperature perturbation result and XX finite-range approximations. Their omission here does not reopen them. Arbitrary disconnected support cardinality, representation-invariant noise range, relaxed commuting-$Q_2$ optimization and uniform defect-family dynamics remain separate questions.